\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\OO}{\mathcal O}

\newcommand{\Perf}{\operatorname{Perf}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Fuk}{\operatorname{Fuk}}

\newcommand{\HF}{\operatorname{HF}}
\newcommand{\CO}{\operatorname{CO}}
\newcommand{\Dsg}{\mathrm D_{\rm sg}}

\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\U}{\mathrm U}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Mas}{\operatorname{Mas}}
\newcommand{\OC}{\operatorname{OC}}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\V}{\mathcal V}
\hypersetup{pdftitle={Plabic charts and Grassmannian mirrors},pdfauthor={Christopher D. Long}}
\title{Plabic charts and Grassmannian mirrors}
\author{Christopher D. Long}
\date{15 December 2026\\[3pt]{\small Revised 17 December 2026}}
\begin{document}
\maketitle
\begin{abstract}
We give a split-closed, two-periodic equivalence between the monotone Fukaya category of the Grassmannian of three-planes and the singularity categories of its Landau--Ginzburg mirror, at every value of the potential. Four Pl\"ucker exchanges per repeated block place each nonzero-valued critical point in a plabic chart. A single ambient circle distinguishes the resulting objects across charts. At zero we use a product of unitary groups and show that every monotone torus object of curvature zero vanishes. Its first disk differential gives enough local systems for every choice of orientation signs. The annulus identity determines the graded Morita type, including in odd complex dimension. The unitary construction also detects the single regular polygon factors in arbitrary rank.
\end{abstract}

\section{The result and its scope}
Work over $\C$ at $q=1$, with a Pl\"ucker line of area one. Write $X=\Gr(k,n)$ and $D=k(n-k)$. We use the monotone Fukaya category of \cite[Section 2, Remark 2.2]{She} with oriented spin branes, zero background class, rank-one complex local systems and parity grading. Fix the convention in which $m_0$ is the signed Maslov-two potential and $c_1(TX)$ acts by $m_0$. Let $D^\pi$ denote the split-closed triangulated envelope. For the Marsh--Rietsch mirror $(Y,W)$ use $\Dsg(Z)=D^b\operatorname{Coh}(Z)/\Perf(Z)$, with idempotent completion indicated by $\pi$. Let $\V_l=\Perf_{\ZZ/2}(\Cl_l)$ for the complex Clifford algebra of a nonsingular quadratic form on $l$ odd generators.

\begin{theorem}\label{main}
For $n\ge4$, $k=3$ and every $w\in\C$, put
\[
 m_w=\#\{I\subset\mu_n: |I|=3,\ n\textstyle\sum_{u\in I}u=w\}.
\]
There are $\C$-linear triangulated equivalences
\begin{equation}\label{hms}
 D^\pi\Fuk_w(X)\ \simeq\ \V_{3(n-3)}^{\oplus m_w}\
       \simeq\ \Dsg(W^{-1}(w))^\pi.
\end{equation}
The nonzero summands at $w\ne0$ are split-generated by objects on tori. The zero summand vanishes unless $n=3m$, in which case $m$ systems on one $\U(3)^{m-1}$ split-generate it. Every monotone torus brane with a rank-one system of curvature zero is a zero object.
\end{theorem}

Taking the direct sum gives the full fibrewise equivalence. For odd $n$ the individual coefficient category is $\Perf_{\ZZ/2}(\C)$. For even $n$ it is $\V_1$, in which a simple object is isomorphic to its shift. The equivalence is abstract. It includes neither a family Floer transform nor the mirror direction involving coherent sheaves on $X$ and a Fukaya--Seidel category. We do not prescribe which chart realization maps to which labelled point. The positive-dimensional assumption avoids the zero function on a point.

\begin{theorem}\label{single}
For $k,m\ge2$ and $n=km$, the Lagrangian $\U(k)^{m-1}$ of Section~\ref{tri} has exactly $m$ rank-one local systems of nonzero self-Floer cohomology for each fixed spin structure. They occupy, one apiece, the quantum fields corresponding to single regular $k$-gons. Their split-closed triangulated span is $\V_D^{\oplus m}$.
\end{theorem}

Castronovo proves the prime ambient case \cite[Theorem 4.9]{Rect} and studies plabic tori, including in $\Gr(3,6)$, in \cite{Cas}. Castronovo--Gorsky--Simental--Speyer \cite[Sections 1.5 and 7]{CGSS} prove the odd ambient two-plane case and isolate chart coverage, potentials and generation as distinct issues. For $3\nmid n$ our result gives the rank-three case of their Conjecture 1.4. For $3\mid n$ we use non-torus branes at zero. Section~\ref{obstruction} explains why torus generators cannot suffice in this case.

We use the signed degeneration method of \cite{Signed} and the one-input and annulus arguments of \cite{Poly}. We include the requisite arguments, replacing the boundary existence step by local deformation with a separate global uniqueness check. The single polygon has a simpler moduli problem than the two polygons in \cite{Poly}. Compare Nohara--Ueda \cite[Section 4]{NUdisc} for unitary fibres and Evans--Lekili \cite[Section 7.4]{EL} for the free orbit in $\Gr(k,2k)$ in characteristic two. Section~\ref{six} is an independent application in rank six.

\section{Quantum and mirror fields}\label{fields}
For general $k$ put $\Omega=\{u:u^n=(-1)^{k-1}\}$. The small quantum cohomology is the product of fields indexed by $k$-subsets $I\subset\Omega$. The classes $c_j(U^*)$ of the dual tautological bundle evaluate as $e_j(I)$, and $c_1(TX)$ as $ns(I)$, where
\[
             s(I)=\sum_{u\in I}u,\qquad b(I)=\prod_{u\in I}u .
\]
Indeed the quantum presentation imposes divisibility of $t^n-(-1)^{k-1}$ by the monic degree-$k$ polynomial with those alternating elementary coefficients. The subsets give distinct evaluations and exhaust the Schubert rank \cite[Section 3]{Karp}, \cite[Section 1]{Rect}. Write $R_w$ for the product of the fields of value $w$.

We use the Pl\"ucker duality isometry $X\simeq\Gr(n-k,n)$, taking annihilators and identifying the dual coordinate space by its dual basis. This is holomorphic and preserves the Pl\"ucker metric by the complementary minor formula. We work on this latter Grassmannian for valuations, and on $k$-planes for the unitary construction. The mirror $Y$ is the locus of $k$-planes where all cyclic interval minors are nonzero. With column vectors extended by $A_{i+n}=(-1)^{k-1}A_i$, put
\[
 W(A)=\sum_{i=0}^{n-1}
 \frac{\Delta_{i,\ldots,i+k-2,i+k}(A)}{\Delta_{i,\ldots,i+k-1}(A)}.
\]
The Jacobi ring identification \cite[Proposition 9.2]{MR} and \cite[Corollary 3.12]{Karp} give a reduced critical scheme with points the row spans of $(u^j)_{u\in I,\,0\le j<n}$. The consecutive determinants are nonzero. The root polynomial expresses the last replacement column in the preceding basis with last coefficient $s(I)$, giving $W(I)=ns(I)$. All critical points are Morse since the first derivatives generate the local maximal ideal.

The singularities of the fibre at $w$ are precisely those points of value $w$. The formal Morse lemma identifies their completions with those of a disjoint union of affine quadratic cones in dimension $D$ of the ambient space. Orlov's theorem \cite[Theorem 2.10]{Orl} identifies the idempotent-completed singularity categories. The schemes are separated, quasi-projective and have enough locally free sheaves. For each quadratic hypersurface the stabilized residue field generates with formal Clifford endomorphism algebra \cite[Sections 4 and 5]{Dyc}. This gives the right side of \eqref{hms} in any rank with the corresponding multiplicity. Empty and smooth fibres give zero.

\section{Supports and the graded annulus argument}\label{annulus}
Fix a curvature $w$. A nonzero object $K$ has a unital length-zero map $f_K=\CO^0_K$ to $H_K=\HF^*(K,K)$, and a length-zero map $g_K=\OC^0_K$ in the other direction. The former factors through $R=R_w$ and the latter lands there. The support consists of the primitive field idempotents $e$ with $f_K(e)\ne0$. We use the associative cohomological product. Use the orientation double cover for the grading. As in \cite[Section 2.3]{She}, one can work with finite full subcategories throughout, adjoining any test object to the proposed generators. The quantum action is central, and its two actions on a mixed morphism agree by the one-input Hochschild cocycle equation. Thus disjoint supports give zero mixed cohomology. An element acting as a scalar constrains the whole support to its corresponding level set.

\begin{lemma}\label{simple}
If $K$ has singleton support and $\dim_\C H_K=2^l$ with $l>0$ and equal parity dimensions, then $H_K\cong\Cl_l$ as superalgebras. A collection of such objects on pairwise different fields generates a split-closed span equivalent to the direct sum of their $\V_l$. If the supports exhaust $R$ they split-generate $D^\pi\Fuk_w(X)$.
\end{lemma}
\begin{proof}
We give the parity details of the argument in \cite[Section 6]{Poly}. The needed facts are from \cite[Section 2]{She}, in the uncurved category of fixed curvature. Propositions 2.2, 2.6, 2.9 and Corollary 2.11 give the summand and module properties. With $\langle\ ,\ \rangle$ the quantum pairing, put $\tau(u)=\langle g_K(u),1\rangle$. By Lemma 2.4 there, $\tau(uv)$ is perfect of parity $D$. For $r\in R$,
\[
                 \langle g_K(u),r\rangle=\tau(f_K(r)u).
\]
Indeed the cap action on the length-zero Hochschild chain of a Floer cycle uses only the zero-input part, and all quantum inputs are even. Hence if $e$ is the unique support then $g_K(u)=\tau(u)e/\langle e,e\rangle$, since distinct field factors pair orthogonally and each restriction is nondegenerate.

By \cite[Lemma 2.15 and Remark 2.9]{She} applied to that chain, $f_Kg_K$ factors up to sign through the degree-$D$ coproduct $\Delta_{0|1|0}:H_K\to H_K\otimes H_K$ followed by composition. No extra inputs are available. On cohomology the one-sided bimodule equations make this component a bimodule map for the outer actions, with the degree shift. Thus $f_Kg_K$ preserves each graded two-sided ideal $J$. For homogeneous $x\in J$, use $x=x1$ and act by $x$ on the outside of $\Delta(1)$. After multiplication every term contains $x$, independent of reordering and Koszul signs. Given $0\ne u\in J$ homogeneous, take $v$ of parity $D-|u|$ with $\tau(uv)\ne0$. Then $f_Kg_K(uv)$ is a nonzero scalar unit in $J$. This proves graded simplicity. Testing only the unit in the annulus would not suffice.

The ordinary radical is parity invariant and proper, hence zero. Parity permutes the simple matrix factors transitively. One factor requires $l$ even. The parity automorphism is inner, implemented after rescaling by an involution. Its two eigenspaces have equal dimension since the difference between even and odd dimensions of the algebra is the square of the difference of their dimensions. For two factors, $2^l=2a^2$ forces $l$ odd. Identifying the factors by parity gives the swap grading on $M_a\oplus M_a$, with even diagonal and odd anti-diagonal, namely $M_a\otimes\Cl_1$ with $M_a$ even. These are the complex Clifford algebras in the stated ranks, by graded two-periodicity.

Pass to a minimal model on the chosen objects. All mixed spaces vanish and the individual algebras are intrinsically formal \cite[Corollary 6.4]{She}. This proves the span assertion. When all fields occur the product of the $f_K$ is injective on $R$. It factors through the closed--open map into Hochschild cohomology of this full subcategory, so \cite[Corollary 2.18]{She} gives split-generation. If $R=0$ then unitality already forces every object to vanish.
\end{proof}

\section{Signed chart tori with a common circle}\label{loop}
Here $2\le k\le n-2$. Let $G$ be a reduced top-cell plabic graph. Use the face ratios $y_\mu=p_\mu/p_\varnothing$ on the mirror, indexed by the nonempty face diagrams. Let $N$ be the exponent lattice, $M$ its dual, $P=\operatorname{Newt}(W|_G)$ and
\[
                 Q=\{a\in M_{\mathbb R}:\langle a,v\rangle\ge-1
                         \text{ for all }v\in P\}.
\]
The face ratios identify the locus on which they are defined and nonzero with an open torus \cite[Sections 5--6]{RW}. The face basis of $M$ is for valuation coordinates, and its dual basis of $N$ indexes winding classes. Write $B=(k)$ for the full first row, a frozen label.

\begin{proposition}\label{circle}
For every such $G$ there is a monotone spin torus $T_G$ with $H_1(T_G)=N$ and signed potential $W|_G$ in these holonomies. It is invariant under the same first coordinate circle on $\Gr(n-k,n)$ for all $G$. In the transported Lie framing the circle acts by translations along $-e_B$, using weights on point coordinates.
\end{proposition}

\subsection{The lattice input}
We recall the argument of \cite[Proposition 4 and Theorem 5]{Signed}. By \cite[Sections 18--19]{RW}, $Q$ is the valuation body of the sum of all cyclic boundary divisors, since tropicalization gives precisely these inequalities. It is bounded, so $0$ is interior to $P$. The sum has class $\OO(n)=-K_X$ and $Q$ differs from $n$ times the hyperplane body by integral translation.

We need that the only lattice points of $P$ are zero and its vertices and each monomial has coefficient one. Use a reduced bipartite realization with degree-one boundary vertices of one colour, its boundary measurement $A$ and right twist $C$. In the matching coordinates of \cite[Proposition 5.13 and Theorem 7.1]{MS}, the minors of $A$ are matching partition functions up to a common factor, with unique matchings for cyclic intervals. Face ratios on $C$ pull back to monomials by the extremal matching formula, with injective integral exponent map into the edge lattice by dominance. The two strand conventions differ by a cyclic shift in the top cell, which preserves $W$ at $q=1$ using signed cyclic extension. Thus we may use the face convention for the right twist.

The covector $C_j$ takes value one on $A_j$ and kills $A_{j+1},\ldots,A_{j+k-1}$. Evaluating the replacement column on $A_{j-1}$ and then applying Cramer's rule gives
\[
 \frac{\Delta_{j-k,\ldots,j-2,j}(C)}{\Delta_{j-k,\ldots,j-1}(C)}
 = C_j(A_{j-1}) =
 \frac{\Delta_{j-1,j+1,\ldots,j+k-1}(A)}{\Delta_{j,\ldots,j+k-1}(A)} .
\]
Write $F_j$ for the denominator matching. The exponents in the edge lattice are $\mathbf1_H-\mathbf1_{F_j}$ for numerator matchings $H$, each with coefficient one. They are distinct within a group, and their boundary projections are $e_{j-1}-e_j$ up to common sign. Dominance and injectivity therefore give distinct terms of coefficient one in face coordinates as well.

For an integral convex combination (meaning that the resulting point is integral), the masses of adjacent groups differ by integers. Thus either one group has mass one or every group has mass $1/n$. In the first case adding $\mathbf1_{F_j}$ gives an integral convex combination of zero-one vectors, forcing all contributors equal. This also proves extremality since the specified boundary projection of a term forces its own group. In the second case a coordinate equal to $1$ requires every denominator to omit the edge. That coordinate is then nonnegative on the entire image, contradicting relative interior at zero unless identically zero. The case $-1$ is symmetric. No other nonzero integer coordinate is possible. This proves the required lattice assertion, in particular primitivity.

\subsection{The action on the degeneration}
In the conventions of \cite{RW} use a diagram $\lambda$ in the $(n-k)\times k$ rectangle. With steps numbered from one starting at the northeast, the vertical steps $J(\lambda)$ index the primal Pl\"ucker coordinate $P_\lambda$, and the horizontal steps index $p_\lambda$. Let $R$ be the full rectangle. The circle weight of $P_\lambda/P_R$ is
\begin{equation}\label{weight}
 \mathbf1_{1\in J(\lambda)}-1
 =-\operatorname{MaxDiag}(B\setminus\lambda)
 =-\operatorname{val}_G(P_\lambda/P_R)_B .
\end{equation}
Indeed the first step is vertical exactly when the first row is full. The last equality is \cite[Theorem 15.1]{RW}, in the $P_R$ trivialization.

The leading exponent in \eqref{weight} suffices only after checking homogeneity. Use the acyclic orientation with sources $1,\ldots,n-k$ of \cite[Remark 6.4]{RW}. In the flow expansion the exponent at a boundary face counts paths with that face to their left. For a simple path this boundary arc is determined by its endpoints, by separation of the disk. Cut between $n$ and $1$. Each nonconstant path goes from an earlier source to a later sink, and the left arc is consistently either the intervening interval or its complement, according to boundary orientation. At any fixed boundary gap its indicator is consequently a difference of two endpoint indicators or one minus that difference. The start and end sets of the nonconstant paths are fixed by $J(\lambda)$ and the source set. Hence all terms have identical boundary exponents. In particular their $B$-degrees agree.

Products of Pl\"uckers span each homogeneous piece of the section ring. After division by the appropriate power of $P_R$, different weights have disjoint monomial sets by the $B$-degree. Thus the valuation filtration is invariant and each value admits an eigenvector lift, by retaining the weight component containing the leading term. By \cite[Lemmas 17.6, 17.9 and Corollary 17.11]{RW}, in sufficiently divisible degree $rn$ we have a saturated semigroup generated in degree one in the new grading. The homogeneous lifts for all lattice points form a basis by the one-dimensional leaves. The one-parameter degeneration can use these lifts. Indeed the presentation ideal is circle homogeneous, and the auxiliary weight realizing its valuation initial ideal may be used to homogenize a circle-homogeneous Gr\"obner basis, since taking weight components preserves the relations. The extra parameter has circle weight zero. The smooth fibre identification is equivariant. Translating the toric weights to $rQ$ changes a common projective weight only. Hence on the dense central torus the circle is $-e_B$.

\subsection{The smooth-fibre disk count}
For clarity we give the higher-index proof needed here. Embed by the basis above, diagonalizing the metric in those coordinates. The normal toric central fibre has projective coordinates $Z_a=c_a\chi^a$ up to common scale, $a\in rQ\cap M$, $c_a\ne0$. Take $r$ sufficiently divisible throughout. Normalize the ambient Fubini--Study form by line area one. The induced class on smooth fibres is $r c_1(TX)$. The central moment torus at zero transports along a short real base interval to $T_t$ by the symplectic connection. The family is smooth over the base near the smooth locus of the central fibre by flatness. Thus transport on compact subsets there is defined for uniform small time. It preserves the circle action by invariance. Carry over the Lie frame and spin structure.

Let $b_a$ be the relative first Chern number of $\OO(1)$ with boundary section $Z_a$, which is nowhere zero on $T_t$. For a disk with winding $v$ and Maslov index $\mu$,
\begin{equation}\label{contact}
 b_a-b_0=\langle a,v\rangle,\qquad b_0=\int\omega=r\mu/2 .
\end{equation}
The first equality follows from boundary ratios. The Hopf connection in the gauge $Z_0>0$ has form zero on the central torus since its angular coefficients are the moment coordinates. Its periods on the transported torus stay zero by Stokes on the swept cylinders, whose tangent directions are horizontal and vertical. This gives the area equality by relative Chern--Weil. To check the last equality use closed classes and the basic disks of the central ray charts transported as smooth disks. Each chart is $\C\times(\C^*)^{D-1}$ and filling the first circle gives index two, winding the primitive ray and $b_0=r$ by a facet coordinate. These properties persist by homotopy. The rays span $N_\mathbb R$ so the relative sequence suffices.

For a holomorphic index-two disk all $b_a$ are nonnegative. By polarity $v\in P$. Zero winding would give a closed class of Chern number one by capping in the torus, using its determinant trivialization. This is impossible since the Chern group is $n\ZZ$. Thus $v$ is a vertex.

Fix $v$ and a basis $m_i$ of $M$ dual in the first position to $v$, so $\langle m_i,v\rangle=\delta_{i1}$. Choose $a$ on the corresponding facet with $a+m_i\in rQ\cap M$ for all $i$, by dilating a rational relative interior point until all other slacks suffice. There are finitely many vertices. Set
\[
             f_i=\frac{c_a Z_{a+m_i}}{c_{a+m_i} Z_a}.
\]
By \eqref{contact} the denominator is nonvanishing on the entire disk, $f_1$ has one simple zero and the others have none. Centrally these are the ray coordinates. In them the transported boundary has the form $\log|f|=\log R'+g_t(\arg f)$ for fixed radii $R'$, with $g_t\to0$ smoothly. Indeed the angular map is close to the original diffeomorphism of tori.

Normalize the mark at $1$ and the zero at $0$, fixing all automorphisms. Then $f_i=R'_i z^{\delta_{i1}}\exp F_i$ with holomorphic logarithms. On the boundary let $a'=\Re F$, $c$ the mean imaginary part modulo $2\pi$, and $H$ the circle Hilbert transform vanishing on constants. We have
\[
              a'(\theta)=g_t(\theta e_1+c+Ha'(\theta)).
\]
For given $c$ this has at most one solution, since $\|H\|_{L^2}=1$ and the periodic lift of $g_t$ has Lipschitz constant less than one. Hence two such disks have identical boundary in the actual torus by angular injectivity. All $Z_b/Z_a$ are holomorphic throughout, giving equality of disks by the maximum principle.

For existence, the central marked basic disks form a compact regular family. In the ray coordinates their parametrized boundary problems have one rotating real line of Maslov two and $D-1$ constant lines. The kernel dimensions $3,1,\ldots,1$ by Fourier expansion equal the respective indices. With the mark and quotient the dimension is $D$ and evaluation is a submersion by translations, hence its constrained linearization is invertible. Work in smooth local trivializations of the family near each compact disk, using the mark and simple zero slice. The implicit function theorem for the disk operator with totally real boundary (for instance in $W^{2,p}$, $p>2$) and prescribed transported output gives a unique nearby disk for each nearby parameter and output. One can impose the slice directly as $u(1)$ equal to the output and $f_1(u(0))=0$. On the parametrized kernel the evaluation at $1$ is onto and its two-dimensional kernel consists of domain automorphisms fixing $1$. Their evaluation at $0$ is an isomorphism onto $T_0\mathbb D$ and the first coordinate has a simple zero. Thus the augmented operator is invertible without differentiating a reparametrization action on a Sobolev space. Compactness of the central parameter torus and local uniqueness glue these branches for uniform small time. More explicitly, any failure of agreement on overlaps for times tending to zero would limit, after restricting to relatively compact parameter patches, to the same central marked disk, contradicting local uniqueness.

The map from transported output to $c$ on these solutions is smoothly close to the identity in central angular coordinates, hence a degree-one local diffeomorphism and a diffeomorphism. This supplies every mean phase. The global uniqueness just proved excludes any further disk, including one leaving the ray neighborhood. The evaluation orientation is positive by \cite[Theorem 11.1(3)]{FOOO} for the framed basic toric disk, whose marked operator and boundary framing are identical here, and by continuity on the regular families. The minimum index is two and a nonconstant sphere has Chern number at least $n$, so there is no positive splitting at this energy on a fixed smooth fibre. This proves the signed count without taking a stable-map limit through the singular fibre.

Scaling by $1/(rn)$ and applying Moser along the convex segment to the standard form preserves all assertions. Indeed the forms are invariant and cohomologous on the identified Grassmannian, and one averages the primitive. This completes the proof of Proposition~\ref{circle}.\hfill$\square$

\section{Four exchanges and the nonzero fibres}\label{three}
Let $k=3$ and let $I=\{u,v,x\}$ consist of distinct $n$th roots. Define $d$ as the least positive integer such that $u^d=v^d=x^d$. Thus $d\mid n$ and $d\ge3$. Up to projective rescaling the Fourier columns have period $d$.

\begin{lemma}\label{triple}
Three columns with pairwise different residues modulo $d$, two consecutive modulo $d$, are independent.
\end{lemma}
\begin{proof}
Translate exponents by scaling the rows. Changing a power by $d$ rescales that column by a common scalar. Thus we may use powers $0,1,r$. If dependent then $z^r=a+bz$ at all three roots. If $ab\ne0$, the equation $|a+bz|=1$ has at most two solutions on the unit circle, since it cuts the circle by a line. If either coefficient vanishes then $d\mid r$ or $d\mid(r-1)$, excluded by hypothesis.
\end{proof}

Number column positions from zero. In the rectangle chart the mutable labels are
\[
                 (0,1,j+2),\quad (0,j+1,j+2),
                   \qquad 1\le j\le n-4.
\]
The other labels are cyclic intervals. A mutable label vanishes precisely when two residues coincide, by Lemma~\ref{triple}. If $d=3$ the point is a triangle. Otherwise the vanishing columns of mutable labels are exactly $j=h-2,h-1$ for the positive multiples $h$ of $d$ strictly below $n$. Flip the four positions in row order, left to right in each row. The following table lists each exchange and the common index of its short Plücker relation.
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Move & Removed & Inserted & Common\\
\midrule
1 & $(0,1,h)$ & $(0,h-1,h+1)$ & $0$\\
2 & $(0,1,h+1)$ & $(0,h-1,h+2)$ & $0$\\
3 & $(0,h-1,h)$ & $(h-2,h-1,h+1)$ & $h-1$\\
4 & $(0,h,h+1)$ & $(h-1,h+1,h+2)$ & $h+1$\\
\bottomrule
\end{tabular}
\end{center}

Here is a check of all four exchanges. Write $A_j=(0,1,j+2)$, $B_j=(0,j+1,j+2)$ and $C_i=(i,i+1,i+2)$. Denote the four inserted triples by $T_1,\ldots,T_4$. After removal of the common index the old and new pairs are crossing diagonals. The sides with common index restored are
\[
\begin{array}{c|cccc}
1&A_{h-3}& B_{h-2}& B_{h-1}& A_{h-1}\\
2&A_{h-3}& T_1& B_h& A_h\\
3&B_{h-3}& C_{h-2}& C_{h-1}& T_1\\
4&T_1& C_{h-1}& C_h& B_h .
\end{array}
\]
All indices are available since $4\le h\le n-4$. The ranges $[h-3,h]$ are disjoint for distinct blocks, including $d=4$. The Pl\"ucker exchange rule preserves maximal weak separation, so the final labels form a reduced plabic chart \cite[Theorem 1.6]{OPS}. The inserted residues are $(0,-1,1),(0,-1,2),(-2,-1,1),(-1,1,2)$. Each passes Lemma~\ref{triple}. This construction is performed on labels before evaluating at the point. In particular we never evaluate a rational mutation formula with zero denominator.

For a triple of unit roots
\begin{equation}\label{poly}
      \prod_{u\in I}(t-u)=t^3-s(I)t^2+b(I)\overline{s(I)}t-b(I).
\end{equation}
Thus $s=0$ precisely for regular triangles, equivalently $d=3$. For a fixed nonzero $s$ the products $b$ distinguish all triples. For example $\{1,a,-a\}$ has sum one for each allowed $a$ and the product is $-a^2$.

\subsection{Separation on different tori}
For $n\ge5$ choose one of the charts just constructed for each nonzero-valued point. Read its face ratios as the holonomies of Proposition~\ref{circle}. At this local system $\rho$ the Floer cohomology has the parity dimensions of the ordinary torus. Indeed in the multiplicative Oh spectral sequence the first differential on $H^1$ pairs with the logarithmic derivative of the potential \cite[Section 3]{JS}. It vanishes at a critical point, and the later differentials vanish on degree one by degree. Generation of the exterior algebra and the derivation rule give collapse. The finite specialization argument in Section~\ref{differential} applies with minimum two.

Let $S$ be the Seidel element of the first coordinate circle. This is a Hamiltonian loop for the standard form. The spin comparison in \cite[Theorem 1.7(a) and Remark 1.8]{Ton} is positive since the action transports the Lie frame to itself. The horizontal steps of $B$ are $2,\ldots,k+1$ in one-based numbering, whereas for the empty diagram they are $1,\ldots,k$. The ratio at the Fourier point multiplies each row of the denominator by its root. Hence
\begin{equation}\label{observable}
        \CO^0_{(T_G,\rho)}(S)
         =\rho(-e_B)1=y_B^{-1}1=b(I)^{-1}1 .
\end{equation}
If the opposite loop convention is used all the scalars are inverted together. The circle used here is on the same symplectic manifold for every chart. In particular \eqref{observable} does not require identifying a Schubert representative of $S$.

All systems of value $w$ have curvature $w$ and nonempty supports in $R_w$. By \eqref{poly} and \eqref{observable} these supports are disjoint. There are exactly $\dim R_w$ such systems, so each occupies one field and together they exhaust $R_w$. This argument does not infer disjointness merely from the existence of different charts. Lemma~\ref{simple} now gives the left equivalence of \eqref{hms} for $w\ne0$.

One can even allow a uniform change of overall sign in the conversion of one-mark counts to curvature. Such a change, with factor $\delta\in\{\pm1\}$, would place the $m_w$ systems in $R_{\delta w}$. The same separation gives $m_w\le m_{\delta w}$, hence equality by applying the inequality twice. The result for each actual curvature is unchanged. This observation would not justify independent sign choices within a chart or between charts. The framed deformation above is what supplies uniformity.

For $n=4$ use $\Gr(3,4)\cong\mathbb P^3$. The Clifford torus has potential $x+y+z+1/(xyz)$ by the basic disk formula \cite{FOOO}. Its four critical systems have $x=y=z$ a fourth root of unity. Their values $4x$ are precisely the four distinct triple values, since a triple omits one fourth root. The same argument needs no circle in this case.

\section{Single regular polygons}\label{tri}
Let $n=km$, $k,m\ge2$, and work on $k$-planes. We now prove Theorem~\ref{single}. In rank three the count of triangles alone will suffice to locate the supports at zero.

\subsection{The unitary orbit and its index}
The column spaces of
\[
       m^{-1/2}\begin{pmatrix}I\\ A_2\\ \vdots\\ A_m\end{pmatrix},
          \qquad A_i\in\U(k),
\]
form an embedded $L\cong\U(k)^{m-1}$ in the first graph chart. Block unitaries act transitively. The displayed orthonormal frame trivializes $U|_L$. The trace connection $\sum_{j=2}^m\tr(A_j^*dA_j)/m$ is closed since each summand is a determinant logarithmic derivative. Thus the Pl\"ucker form restricts to zero, and $\dim_\mathbb R L=k^2(m-1)=D$ gives the Lagrangian property. Fix an orientation and a spin structure, available by parallelizability.

For $1\le i\le m$ let $\beta_i$ be the disk obtained from the identity stack by changing slot $(1,1)$ of block $i$ to $z$. It has line-normalized area $1/m$. Indeed only the first column varies, orthogonally to the constant others, and the Pl\"ucker norm squared is proportional to $m-1+|z|^2$. Integration of $\frac{\mathrm i}{2\pi}\partial\bar\partial\log(m-1+|z|^2)$ gives the assertion. The boundaries for $i\ge2$ are the standard determinant generators and that of $\beta_1$ is minus their sum by normalization of the first block. The map $H_2(L)\to H_2(X)$ vanishes by the area test. The exact sequence now shows that $\sum_i\beta_i$ is the image of a line, and that the $\beta_i$ form an integral basis of $H_2(X,L)$. They have identical Maslov index by permutation of the blocks. Since the sum has index $2km$, each has index $N=2k$. This proves monotonicity on relative homology and the Maslov minimum. In particular $m_0=0$.

\subsection{All minimal disks}
Let $D_i$ be the hyperplane divisor where block projection $i$ drops rank. It misses $L$ and $D_i\cdot\beta_j=\delta_{ij}$. Every holomorphic disk of minimum area has nonnegative intersection numbers summing to one. It thus has exactly one exceptional block, with one simple determinant zero. There can be no positive splitting, since a sphere costs at least one and any nonconstant disk costs at least $1/m$.

Fix the boundary output at the identity plane and normalize the graph by a nonexceptional block. Each other block is a holomorphic matrix with unitary boundary and value $I$ at the output. An invertible block is constant by the maximum principle for it and its inverse, which force both to be contractions everywhere. The exceptional block is
\[
                      I-P+b(z)P ,
\]
where $P$ is the orthogonal projection onto its kernel line at the simple zero, and $b$ is the Blaschke factor with that zero and value one at the output. Indeed dividing on the right by the displayed factor has removable singularity because the matrix kills the kernel line there. The quotient is invertible and unitary on the boundary, hence constant. Normalizing mark and zero makes $b=z$. Thus for each $i$ there is one based family $\mathbb P^{k-1}$, with no automorphism group.

In this graph chart the boundary problem is the product of unitary matrix conditions. For parametric variations at $\diag(z,I)$ write the four blocks as $d,a,c,E$. On the circle
\[
            E=-E^*,\qquad a=-z c^*,\qquad d=-z^2\overline d .
\]
The first forces $E$ constant. The second allows exactly the constant and linear modes of the column $c$, determining $a$. The third has three real parameters by reflection. Thus the real kernel dimension is $(k-1)^2+4(k-1)+3=k^2+2k$. Every other variable block contributes $k^2$. This is the parametrized Fredholm index $D+2k$, proving regularity. Evaluation is submersive by transitivity, and the based quotient has dimension $2k-2$. The kernel line recovers the parameter smoothly. This argument also covers the first exceptional block, using another block for the graph.

\subsection{The differential and its signs}\label{differential}
We detail which oriented count is required, following \cite[Section 5]{Poly}. Use the spin pearl complex and its product and PSS comparison \cite[Sections 4--5 and 7.3, Theorem 4.17]{Zap}, \cite[Section 2.3]{Smith}. A self local system weights each disk by its boundary holonomy. Transports on gradient segments cancel and gluing multiplies weights, so this extension preserves the identities. The first page is $H^*(L;\C)$ with cup product and an energy variable. The page-$r$ differential is a derivation of ordinary degree $1-rN$ when that variable is suppressed. Indeed the filtered product is a chain map and induces the page products.

The first positive differential $H^{N-1}\to H^0$ pairs its input with the free-boundary-mark evaluation on the based families, weighted by holonomy. To see this, take Poincar\'e duals and one Morse maximum at the output. Its stable space is a point. A pearl of energy one unit has just one disk, with the incoming mark on the oriented unstable chain of dimension $D-(N-1)$ and the outgoing mark at the maximum. The coefficient of the maximum computes the fundamental class. The input cycle may avoid the output. The two ends of the free-mark interval then miss it as well. Broken unstable chains cancel in the Morse cycle, and lower-dimensional strata miss the transverse zero-dimensional pairing. Equivalently one evaluates on the based family times its boundary circle. Regularity, compactness and submersive output proved above allow small generic changes of data by oriented continuation. At this energy a nonconstant bubble cannot split off leaving positive energy, and with one output and one free mark the constant collision maps to the output. Thus one can use the computed cycle even if higher operations require generic data.

Specifically, for the oriented free-mark space $F$ and unstable chain $Z$, the incidence determinant is $\det TF\otimes\det TZ\otimes(\det TL)^\vee$ by the one-disk evaluation exact sequence \cite[Section 4.2.2]{Zap}. Fixing the output and freeing the other mark gives the same quotient as fixing both and dividing by their stabilizer. The orientation conversion is constant by connectedness of the free interval. The normal factors for the Morse incidence have fixed dimensions for all these inputs. The spin orientation thus gives one sign $\sigma_i$ per connected projective family, relative to complex orientation times the oriented circle, independently of the class paired with its evaluation. We allow these signs to vary arbitrarily.

For $2\le j\le m$ let $b_{j,r}$ be the slant of $c_r$ of the bundle clutched over $S^1\times\U(k)$ by the universal matrix on block $j$, $1\le r\le k$. These classes have degrees $2r-1$. For a boundary family the moving line $S$ is tautological on $\mathbb P^{k-1}$. In first-block coordinates the loop in block $j$ acts on it with winding $v_j$ and fixes the complement. For exceptional block $i\ge2$ the vector $v$ is the $i$th coordinate vector in indices $2,\ldots,m$. For exceptional block one, normalization on the boundary inverts the moving matrix in every other block, giving $v=(-1,\ldots,-1)$.

With $h=c_1(S^*)$ and $\tau$ the generator on the clutching and boundary circles oriented to measure positive winding, the clutched total Chern class is
\[
             c(S^\perp)(1-h+v_j\tau)=1+\frac{v_j\tau}{1-h}.
\]
Thus the two circle integrations give $v_j h^{r-1}$. This also checks that the $b_{j,r}$ generate. In a single block restrict the positive moving-line cycle to $\mathbb P^{r-1}\times S^1$ inside a fixed $\C^r$. The slice at $1$ is constant, so every positive-degree class pulls back into the circle ideal, and decomposables vanish. The displayed pairing is one. Since $H^*(\U(k);\C)$ is exterior with one generator in each of these degrees, indecomposability suffices.

Let $z_j$ be the determinant holonomies. Only the top generators can have nonzero first differential. By the evaluation calculation, with consistent choice of generator orientations,
\begin{equation}\label{sign}
 d_1 b_{j,k}=\left(\sigma_j z_j-\frac{\sigma_1}{\prod_{a=2}^m z_a}\right)1.
\end{equation}
For every sign assignment the simultaneous zeros are exactly
\[
          z_j=t/\sigma_j,\qquad t^m=\prod_{i=1}^m\sigma_i.
\]
At these $m$ distinct solutions higher differentials vanish on all generators by degree, hence identically. At any other system the first differential hits the unit and the complex on that page is contractible after inverting the energy parameter.

For precision, specialize by first splitting the ordinary Morse complex onto its cohomology. Transfer the perturbed differential using the Morse homotopy of degree $-1$. A term of total positive energy $r$ in minimum units has degree $1-rN$, including the intervening homotopies. In the perturbation series each additional positive term with a homotopy lowers ordinary degree by at least $N$, so all series terminate. With earlier coefficients zero the next is exactly the next page differential. Thus collapse gives zero transferred differential at parameter one. In the acyclic case multiplication by a class sent to one contracts the first coefficient. This homotopy has degree $N-1$, so its anticommutator with the full differential is the identity plus a strictly degree-lowering term. The latter sum is invertible and commutes with the differential, giving a contraction after specialization. This proves the exact count and the equal parity dimensions $2^{k(m-1)-1}$ for each surviving system.

\subsection{Separating the systems}
Rotate the first coordinate of \emph{block two}. This ambient Hamiltonian loop acts by left translation on $A_2$, fixing all other graph matrices. Its orbit is precisely the positive determinant generator there. The orientation comparison of \cite[Theorem 1.7(a)]{Ton} gives $\pm z_2$ on the Floer unit for its Seidel element, with a common sign for the fixed spin structure. The sign is positive for the left Lie frame. Inversion under an opposite convention has no effect on distinctness. Therefore the $m$ nonempty supports are pairwise disjoint. This loop need not be identified with the loop on the dual Grassmannian used in \eqref{observable}.

Since $U|_L$ is trivial, $\CO^0(c_j(U^*))=0$ for $1\le j<k$ by \cite[Proposition 5.2]{Smith}. In fact the input degree is strictly below $N$, so the classical restriction is the only possible term. Thus every field in these supports has root polynomial $x^k-a$ with $a^m=(-1)^{k-1}$. There are exactly $m$ such fields. Hence each object occupies a singleton and they exhaust the regular polygons. Lemma~\ref{simple} gives a copy of $\V_{k(m-1)}$ for each, equivalent to $\V_D$ since $k^2(m-1)-k(m-1)$ is even. This proves Theorem~\ref{single}.

In rank three \eqref{poly} already forces this support condition at zero, with no Chern restriction result needed. When $3\nmid n$ the zero field product is empty. Otherwise $m=n/3$ and the preceding objects exhaust it. Lemma~\ref{simple} and Section~\ref{fields} give \eqref{hms} for the remaining fibre.

\paragraph{Example.}
For $\Gr(3,6)$ there are two systems on $\U(3)$, each of Floer dimension eight and graded algebra $\Cl_3$. The quadratic mirror germs have ambient dimension nine, giving the same odd Morita type. For $\Gr(3,12)$ there are four zero systems on $\U(3)^3$. The value $12$ already has five triples containing $1$ and an antipodal pair. Equation~\eqref{observable} separates these five.

\section{The obstruction to torus generation}\label{obstruction}
It is useful to distinguish absence from a plabic chart from absence of a torus object. A triangle point cannot lie in any of the charts. Indeed rescale columns independently according to their residues modulo three. The Fourier row space is invariant since its rows span the vectors supported on each residue with the given common geometric progression there. If all face coordinates were nonzero, the rescaling, which acts diagonally on face ratios, would fix each coordinate function and thus act trivially on the dense chart. This is impossible, since ratios of minors with different residue multiplicities have nontrivial weights. Here $n=3m\ge6$. The following argument works without any choice of chart.

\begin{proposition}\label{obstruct}
In a positive-dimensional complex Grassmannian $\Gr(k,n)$, if some monotone spin torus has a rank-one system of curvature zero with nonzero self-Floer cohomology, then $\dim R_0\ge n$.
\end{proposition}
\begin{proof}
First, nonzero orthogonal objects of one curvature have disjoint supports. Indeed $\operatorname{im}g_K=(\ker f_K)^\perp$ by the perfect pairing and adjunction in Lemma~\ref{simple}, so it is the sum of all supported fields. With $J$ as the inner boundary object the same annulus on a length-zero chain factors $f_Jg_K$ through $\HF^*(J,K)\otimes\HF^*(K,J)$ up to shift and sign. If the mixed groups vanish the composition is zero, proving disjointness.

Two different characters of a fixed spin torus at the same curvature have zero mixed cohomology, as in the proof of \cite[Proposition 3.9]{JS}. The Oh filtration for a small Morse push-off starts with cohomology with coefficients in the ratio local system, because the two sides of a local strip transport in opposite directions. The local complex is acyclic since a circle factor with holonomy $\lambda\ne1$ has differential $\lambda-1$. Its contraction persists after specialization. Indeed positive terms followed by the Morse contraction strictly lower ordinary degree, as in Section~\ref{differential}. The same energy filtration works for arbitrary complex characters because the ratio only weights local gradient lines, and along each positive strip the two parallel transports multiply under breaking. A small graph perturbation changes areas by a uniformly small action error. Capping the short chords then excludes negative Maslov levels by monotonicity, and the zero level is local by the energy bound for escaping a fixed Weinstein neighborhood. This argument uses no isolation hypothesis. Thus the number of distinct surviving zero systems on any one torus is bounded by $\dim R_0$.

Let $F$ be its disk potential. For a torus the nonzero systems are exactly the critical points of $F$ by the degree-one calculation in Section~\ref{three} and the acyclic case in Section~\ref{differential}. This includes the case of Maslov minimum greater than two, when $F=0$ and the first differential is zero on degree one. In particular $F$ cannot vanish identically, since that would give infinitely many surviving zero systems. Define a character on the torus by
\[
 \chi(v)=\exp(2\pi\mathrm i\Mas(\beta)/(2n)),\qquad \partial\beta=v.
\]
Lifts exist by simple connectivity of the Grassmannian and their ambiguity has Maslov index divisible by $2n$. Every monomial of $F$ has $\chi$-weight $\zeta=\exp(2\pi\mathrm i/n)$. Hence $\chi$ has exact order $n$ and $F(\chi z)=\zeta F(z)$. A surviving zero system has $n$ distinct twists, all surviving at zero. This proves the bound.
\end{proof}

For $k=3$ the rank at zero is at most $n/3$. This proves the last assertion of Theorem~\ref{main}. Thus all fibres admit torus split-generators exactly when $3\nmid n$, in the category specified in Section~1.

\appendix
\section{A periodic chart in rank six}\label{six}
For $n=30m$, $m\ge1$, we construct one plabic chart that accounts for the entire free rotation orbit of zero-valued characters. This gives a subcategory, with no assertion of generation of the whole zero fibre.
Rotate the roots of $x^n=-1$ together into $\mu_n$, which preserves zero sums and all minor nonvanishing tests. Write $\eta$ for a primitive thirtieth root. The exceptional template is
\[
 E=(\mu_5\setminus\{1\})\cup -(\mu_3\setminus\{1\})
     =\{\eta^a:a\in\{5,6,12,18,24,25\}\}.
\]
Its sum is zero.

\begin{proposition}
The zero sums of six distinct roots consist of paired sets, two nonopposite triangles, and the $n$ rotations of $E$. The numbers in these three classes are respectively
\[
        \binom{n/2}{3},\qquad \binom{n/3}{2}-n/6,\qquad n.
\]
Only the last class has free cyclic orbits.
\end{proposition}
\begin{proof}
The classification needed is classical \cite[Table 1 and Theorem 3]{PR}. A minimal positive vanishing sum of weight at most six is a pair, a triangle, a pentagon or the rotated relation $(R_5:R_3)$ displayed here as $E$. Decomposing into minimal relations leaves only three pairs, two triangles, or $E$. A union of two triangles is paired exactly when they are opposite, giving $n/6$ exclusions. For the stabilizer of $E$, the coset of multiplicity four modulo $\mu_5$ is unique. Within $\mu_5$ the four elements have a unique missing point, so any stabilizer fixes that point. All rotations giving subsets of $\mu_n$ are by elements of $\mu_n$. This proves the counts.
\end{proof}
\subsection*{A repeatable certificate}
Write the rectangular labels, in zero-based column positions, as
\[
 R_{ij}=\{0,\ldots,5-i\}\cup\{6-i+j,\ldots,5+j\},
   \qquad 1\le i\le6,\quad 1\le j\le n-6.
\]
Add the initial interval $R_{00}$. Mutable positions have $1\le i\le5$ and $1\le j\le n-7$. The accompanying file \texttt{six-routes.json} records four lists of Pl\"ucker exchanges, each at its position in the changing quiver. Position names are retained under mutation.
\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
List & Columns & Moves & Application\\
\midrule
left & $1$--$5$ & 15 & once at the left end\\
center & $7$--$13$ & 25 & once per period\\
seam & $16$--$35$ & 955 & between consecutive periods\\
right & $17$--$23$ & 54 & once at the right end\\
\bottomrule
\end{tabular}
\end{center}
Start with left. For $r=0,\ldots,m-1$ apply center shifted by $30r$ columns, then seam with that same shift unless $r=m-1$, when one applies right with that shift. The total is $94+980(m-1)$ moves.

\paragraph{Why a finite check suffices.} The initial quiver edges change column by at most one. The mutation sets of any two lists have at least one unmutated column between them. There is no arrow between the sets and mutation inside either cannot create one, by the two-path rule. Hence the exchanges of each list depend only on its initial strip and immediate neighbors. Arrows involving two unmutated neighbors never affect an exchange in the strip. The initial labels on a translated strip have the same fixed prefix and the same suffix translated by $30r$, hence identical residues modulo 30. The one exceptional initial corner belongs to the fixed left end. For the right list its end neighbors are always frozen as in the first period. Consequently $m=1,2$ check every end, interior and interface type, including the unmodified columns. The label transport in this argument is spelled out below.

\paragraph{Exact nonvanishing.} For every final label $J$ the verifier evaluates $\det(\eta^{aj})_{a\in\{6,12,18,24,5,25\},\ j\in J}$ by sending $\eta$ to $2134$ of exact order $30$ in $\mathbb F_{10111}$. Every residue is nonzero. A zero over the cyclotomic field would reduce to zero. Multiplying each root by a common phase rescales columns and therefore preserves the certificate. The verifier checks the actual four sides and diagonals of each exchange, and independently checks final pairwise weak separation.

For the induction, every changing label is obtained by taking the other diagonal with the same common set. This uses only column indices already present in the strip and its immediate neighbors. On translated center, seam and right strips these indices split into a fixed prefix in $[0,5]$ and indices greater than $5$ shifted together. This is an order-preserving injection before reduction, so every exchange, including its equality and ordering tests, transports. All exchanges preserve maximal weak separation by \cite{OPS}. The lists and a Python verifier are supplied with the source.

\subsection*{The fields}
The chart contains the $n$ distinct zero points from $E$. Each gives a Morse critical local system. By \cite[Theorem A and Proposition 3.9]{JS} isolated Morse points on this single torus select distinct fields. Indeed the local Jacobian factors are copies of $\C$, and specializing the universal length-zero map to the critical system takes its unit to the nonzero Floer unit. It remains to see why the fields are free under rotation.

Use the character $\chi$ and root $\zeta$ of Proposition~\ref{obstruct} on this torus. The $n$ twists of a Morse system select distinct fields. To see their quantum labels, use the perfect Morse model of the torus. Its differential vanishes by the full rank established above. The image of $c_j(U^*)$ is scalar by singleton support. Its coefficient at the degree-zero unit comes from total Maslov index $2j$ by the index formula for the pearl module action \cite{Zap,Smith}. Every term contributing to it thus picks up $\zeta^j$ under the twist, since transports on gradient segments cancel. The elementary symmetric functions determine the label. Consequently twisting rotates that label by $\zeta$, up to simultaneous inversion of the rotation convention. It must be free. There are exactly $n$ such fields at zero, so the obtained objects exhaust them. By Lemma~\ref{simple} their span is $\V_{6(n-6)}^{\oplus n}$. For $n=30$ this accounts for $30$ of $455+40+30=525$ fields.

\paragraph{Disclosure.} OpenAI ChatGPT developed and audited the arguments and generated the text. Python and SymPy were used for supplementary finite checks. No human verification is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}